\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=24mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,amssymb,mathpazo}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Twin primes and a one-sided almost-prime Goldbach problem},pdfauthor={Rui Hao},
 pdfsubject={Number theory},pdfkeywords={Twin primes, Goldbach decompositions, almost primes, Chen's sieve}}
\definecolor{ink}{HTML}{173C4B}
\definecolor{accent}{HTML}{22615F}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}{-2.4ex plus -.5ex minus -.2ex}{1.2ex plus .2ex}{\normalfont\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}{-1.9ex plus -.3ex minus -.2ex}{.65ex plus .2ex}{\normalfont\large\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{result}{7pt}{4pt}{\normalfont}{}{\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{result}
\newtheorem*{thm}{Theorem}

\newtheorem*{prop}{Proposition}
\newcommand{\topic}[1]{\par\smallskip\textbf{#1.}\enspace}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\PP}{\mathbb P}

\newcommand{\BB}{\mathcal B}
\newcommand{\SSer}{\mathcal S}
\newcommand{\ee}{\varepsilon}
\newcommand{\ph}{\varphi}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\tw}{\mathrm{TW}}
\newcommand{\asympA}{\asymp_{A_0}}

\newcommand{\llc}{\ll_{C,\ee,H}}
\newcommand{\coeffs}{1\le a_i,b_i\le(\log x)^C}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/pdf/#1}{arXiv:#1}}
\newcommand{\code}[1]{{\small\fontencoding{OT1}\fontfamily{cmtt}\selectfont #1}}
\begin{document}
\thispagestyle{plain}
{\color{accent}\small\textsc{Analytic number theory}\hfill December 28, 2026\par}
\vspace{6pt}
{\color{ink}\LARGE\bfseries Twin primes and a one-sided\\[2pt]almost-prime Goldbach problem\par}
\vspace{4pt}
{\large Rui Hao\par}
\vspace{4pt}
{\color{accent}\hrule height .65pt}
\vspace{5pt}
\begingroup\small
\textbf{Abstract.} Let \(M_D=\lcm(1,\ldots,D)\). We prove that the twin prime conjecture
is equivalent to the following assertion for arbitrarily large integers
\(D\). There is a composite \(m\equiv1\pmod{M_D}\) and an integer
\(1<h<D^2\) such that \(m-h\) is a prime exceeding \(D\) and \(m+h\)
has at most two prime factors, counted with multiplicity, all greater
than \(D\). For each offset \(1<h<D^2\) with \(\gcd(h^2-1,M_D)=1\), we obtain
order \(K(\log D/\log K)^2\) such centers \(m=1+M_D(t+1)\) with
\(K\le t<2K\) and all prime factors on the right at least \(K^{1/10}\),
uniformly for \(8\le D\le A_0\log\log K\) with \(A_0>0\) fixed.
We verify the constant-weight hypotheses of the two-form sieve of
Matom\"aki and Shao. The equivalence leaves the twin prime conjecture open.\par
\par
\endgroup

\section{A one-sided equivalence}
A short representation \(2m=(m-h)+(m+h)\) with prescribed center
\(m\equiv1\pmod{M_D}\) and two prime summands greater than \(D\)
forces twins at \(h\) for \(1<h<D^2\)~\cite{HA}. Here we seek a
converse after relaxing one summand while retaining both small-prime
exclusions.

Take integers \(D\ge8,\ M=M_D=\lcm(1,\ldots,D)\) and put
\[
 T_D=\{h\in\mathbb Z:1<h<D^2,\ \gcd(h^2-1,M)=1\}.
\]
Let \(\PP\) denote the primes and \(P_2\) the integers greater than
one with at most two prime factors counted with multiplicity. Call
\(v>1\) \(z\)-rough if its least prime factor \(P^-(v)\) is at least
\(z\). Write \(\tw\) for the twin prime conjecture.

\begin{thm}[Equivalence]
The assertion \(\tw\) holds if and only if for arbitrarily large
\(D\) there exist integers \(k\ge1\) and \(1<h<D^2\) for which
\[
 \begin{gathered}
 m=1+kM\ \text{is composite},\qquad m-h\in\PP,\quad m-h>D,\\
                 m+h\in P_2,\qquad P^-(m+h)>D .
 \end{gathered}                                               \tag{1}
\]
\end{thm}

We construct centers using the following quantitative assertion.
For an integer \(K\) let \(B_D(h;K)\) count integers \(K\le t<2K\)
satisfying (1) with \(k=t+1\) and \(P^-(m+h)\ge K^{1/10}\).
We use natural logarithms.

\begin{thm}[Count for each offset]
For each fixed \(A_0>0\) there is \(K_0(A_0)\) such that, uniformly for
\[
 K\ge K_0(A_0),\qquad 8\le D\le A_0\log\log K,\qquad
 1<h<D^2,\qquad L=\frac{\log D}{\log K},                       \tag{2}
\]
we have
\[
 \begin{cases}
 B_D(h;K)\asympA KL^2 & h\in T_D,\\
 B_D(h;K)=0 & h\notin T_D .
 \end{cases}                                                   \tag{3}
\]
The constants in the two-sided estimate depend at most on \(A_0\).
\end{thm}

\clearpage
\section{From an offset to centers}\label{sec:lift}
\topic{The local input}
For each prime \(p\le D\), \(m-h\equiv1-h\) and
\(m+h\equiv1+h\pmod p\). Thus (1) implies \(h\in T_D\).
Membership forces \(6\mid h\) modulo \(2\) and \(3\), excluding
the unit \(h-1=1\). Both \(h-1,h+1\) lie in \((1,D^2]\).
A composite there has a prime divisor at most \(D\), so
\[
 h\in T_D\quad\Longleftrightarrow\quad
 h-1,h+1\in\PP,\quad h-1>D
 \quad(1<h<D^2).
\]
This gives the zero case of (3) and the implication from (1) for
unbounded \(D\) to \(\tw\).

Conversely, given a sufficiently large twin pair \(h-1,h+1\), choose
\(D=\lfloor\sqrt h\rfloor+1\). Then \(D<h-1,\ h<D^2\) and \(h\in T_D\).
For each fixed pair \(D,h\), (3) applies for arbitrarily large \(K\)
and supplies centers satisfying (1). These \(D\)'s are unbounded under
\(\tw\). It remains to prove the positive case of (3).

\topic{Analytic input}
We need the following specialization of
Matom\"aki and Shao~\cite[Theorem~6.4]{MS}. The Appendix verifies
their distribution conditions and proves the estimate with constant
weight.
\begin{prop}[Two linear forms]\label{prop:sieve}
Let \(C>0\) be fixed. Suppose \(L_i(n)=a_i n+b_i\) have integer
coefficients \(\coeffs\), and \(\Delta=a_1b_2-a_2b_1\ne0\).
Let \(\nu(p)\) count the roots of \(L_1L_2\) modulo \(p\) and assume
\(\nu(p)<p\) for every prime \(p\). Put
\[
 \SSer=\prod_p\frac{1-\nu(p)/p}{(1-1/p)^2}.
\]
Uniformly for sufficiently large \(x\), the number of integers
\(x\le n<2x\) with \(L_1(n)\) prime and \(L_2(n)\) an \(x^{1/10}\)-rough
member of \(P_2\) is \(\gg_C\SSer x/(\log x)^2\).
\end{prop}

\topic{Size of the modulus}
We use \(M\ge 2^{D-1}>D^2\) and \(\log M=O(D)\).
For \(0\le j<D\), \(D\binom{D-1}{j}=D!/(j!(D-1-j)!)\) divides \(M\).
Indeed each prime power \(q=p^a\le D\) contributes at most one to
the valuation difference, since
\(\lfloor D/q\rfloor-\lfloor j/q\rfloor-\lfloor(D-1-j)/q\rfloor\le1\).
Averaging over \(j\) gives the lower bound, and the upper bound is
Chebyshev's estimate for \(\sum_{p^a\le D}\log p\).

\topic{The progression}
For \(h\in T_D\) apply the proposition at \(x=K\) with
\[
 L_1(t)=Mt+M+1-h,\qquad L_2(t)=Mt+M+1+h,\qquad
 \Delta=2Mh\ne0.
\]
Both constant terms are positive, and all coefficients are at most
\((\log K)^{C(A_0)}\) by (2) and the estimates for \(M\).
No prime \(p\le D\) gives a root. For \(p>D\) there are two
distinct roots unless \(p\mid h\), when there is one. At most one
prime \(p>D\) divides \(h<D^2\). This proves admissibility and gives
\[
 \SSer=\prod_{p\le D}(1-1/p)^{-2}
 \prod_{p>D}\left(1-\frac1{(p-1)^2}\right)
 \prod_{\substack{p>D\\p\mid h}}\frac{p-1}{p-2}
 \asymp(\log D)^2                                              \tag{4}
\]
by Mertens' product theorem. We obtain \(\gg_{A_0} KL^2\) values
of \(t\) before imposing compositeness of \(m\).

\clearpage
\section{Removing prime centers}
The upper-bound sieve of Tao and Ter\"av\"ainen~\cite[Lemma~3.2]{TT}
bounds the number of integers in an interval of length \(Y\) avoiding
\(\omega(p)\) classes modulo each prime \(p\le Y\) by a constant times
\[
                Y\prod_{p\le Y}(1-\omega(p)/p).
\]
The constant depends only on a uniform bound on \(\omega(p)\).
This follows for translated intervals by translating the forbidden
classes. We use \(\omega(p)=0\) for unused primes.

Put \(Z=K^{1/10}\). In (2), \(D<Z\) for large \(K\).
Let \(B^\ast\) count the \(t\)'s passing the two summand conditions
in (3) without any restriction on primality of \(m\), and let
\(B^{\rm pr}\) be the part for which \(m\) is prime.
For \(D<p<Z\) the map \(t\mapsto m\) is invertible modulo \(p\).
The first count avoids \(m\equiv h,-h\pmod p\). The second also
avoids \(m\equiv0\pmod p\). At the possible prime \(p>D\) dividing
\(h\) the classes coincide, giving a correction at most
\((p-1)/(p-3)\le5/4\). Therefore Mertens' theorem gives
\[
 B^\ast\ll K\left(\frac{\log D}{\log Z}\right)^2\ll KL^2,
 \qquad
 B^{\rm pr}\ll K\left(\frac{\log D}{\log Z}\right)^3\ll KL^3. \tag{5}
\]
As \(L=o(1)\) uniformly, subtraction from the lower bound following
(4) leaves \(B_D(h;K)=B^\ast-B^{\rm pr}\gg_{A_0}KL^2\). The first
bound in (5) supplies the upper estimate. This proves (3) and the
equivalence.

\subsection{Quantifiers and limitations}
The construction first fixes \(D,h\), then lets \(K\) grow. Entering
(2) requires \(K\ge\exp(\exp(D/A_0))\). These bounds give no
corresponding theorem for \(K\le\exp(O(D))\). They provide arbitrarily
large centers for each admissible offset. Growth of the center alone
does not produce new twin primes.

The right-hand relaxation has a concrete effect. For \(D=8,\ M=840\)
and \(h=12\), the center \(m=8401=31\cdot271\) has
\[
 m-h=8389\in\PP,\qquad m+h=8413=47\cdot179 .
\]
Both prime factors exceed \(8\), so (1) holds, while the right summand
is composite. This example concerns (1), independently of the
threshold for \(K\) in (2). The reverse construction with two genuine
prime summands remains open. The equivalence supplies no comparison
of the difficulty of proving the two existence statements.

\topic{Relation to other formulations}
Pandey~\cite[Conjecture~1 and Proposition~1]{Pandey} uses even numbers
with a prime summand belonging to a twin pair. Here the two primes
separated by two come from the offset. The analytic step in the
opposite direction is to realize each admissible offset on the
prescribed progression with the right summand in \(P_2\).

\clearpage
\appendix
\section{The constant-weight two-form estimate}\label{sec:appendix}
This appendix proves the proposition in Section~\ref{sec:lift} in the
range of coefficients used here. We follow Matom\"aki and
Shao~\cite[Hypothesis~6.3, Theorem~6.4 and Appendix~A]{MS}, taking
\(\omega_n=1\). We give the distribution estimates, keep the triple
products as sets throughout, and specify the cutoff in each upper
sieve. All references to numbered parts of their appendix refer to
version~2 of the preprint.

Use the notation of the proposition. Admissibility implies
\((a_i,b_i)=1\), since a common prime divisor would give \(p\) roots.
Fix a sufficiently small \(\ee\in(0,1/30)\), to be chosen at the end.
Set
\[
 z=x^{1/10},\qquad b=\tfrac13-\ee,\qquad w=x^b,\qquad
 R_0=x^{1/2-\ee},\qquad A=L_2(x),\quad Y=L_2(2x).
\]
An unqualified sum over \(n\) is over integers \(x\le n<2x\). All
error estimates are uniform in the coefficients for fixed \(C,\ee\).

\subsection{Primes in the first form}
For \(d\) coprime to \(a_2\Delta\), define
\[
 E_0(d)=
 \sum_{\substack{n:\ d\mid L_2(n)\\ L_1(n)\in\PP}}1
 -\frac{a_1}{\ph(a_1d)}\sum_n\frac{1}{\log L_1(n)}.
\]
We claim that for every fixed \(H>0\),
\[
 \sum_{\substack{d\le2R_0\\(d,a_2\Delta)=1}} |E_0(d)|
     \llc \frac{x}{(\log x)^H}.                              \tag{6}
\]
Indeed \(d\mid L_2(n)\) selects one class of \(n\bmod d\), hence one
class of \(L_1(n)\bmod a_1d\). This class is coprime to \(a_1\) by
primitivity and to \(d\) by \(a_2L_1-a_1L_2=-\Delta\).
The moduli \(a_1d\) are distinct. They are at most
\(2a_1x^{1/2-\ee}\), below \((a_1x)^{1/2}/(\log x)^B\) for every
fixed \(B\) and large \(x\).

Apply Bombieri--Vinogradov~\cite[Theorem~17.1]{Ked} at the two
endpoints and under partial summation between them. All arguments
are comparable to \(a_1x\). The contribution of higher prime powers is
\(O(R_0\sqrt{a_1x}\,(\log x)^2)\) and endpoint rounding costs
\(O(R_0)\). Replacing the integral of \(1/\log u\) by the corresponding
sum at \(u=L_1(n)\) costs \(O(a_1/\ph(a_1d))\) per modulus by
monotonicity. The total is \(O(a_1\log x)\) since
\(\sum_{d\le X}1/\ph(d)\ll\log(2X)\). Taking a sufficiently large
logarithmic saving gives (6).

This proves part~(1) of Hypothesis~6.3. The well-factorable weights
of level \(R_0\) there are bounded by one. Convolving a prime interval
\([P,P')\), \(z\le P\le w,\ P'\le2P\), with such a weight of level
\(R_0/P\) gives bounded coefficients supported on \(d\le2R_0\), since
each \(d\) has only boundedly many prime divisors at least \(z\).
The factor \(\mu^2(d)\) is harmless in (6).

\subsection{The two sets of triple products}
For \(j=1,2\) let \(\BB_j\) consist of the integers in \([A,Y)\)
representable as \(p_1p_2p_3\) with primes \(p_i\), \(p_3\ge z\), and
\[
 \begin{array}{ll}
 j=1: & z\le p_1<w\le p_2\le (Y/p_1)^{1/2},\\
 j=2: & w\le p_1\le p_2\le (Y/p_1)^{1/2}.
 \end{array}                                                   \tag{7}
\]
These are the sets of \cite[(6.2)]{MS} restricted to the interval
of interest. An integer is counted once in each set to which it
belongs. Put
\[
 \begin{split}
 \delta_1&=\int_{1/10}^{b}\int_b^{(1-u)/2}
          \frac{\dd v\dd u}{uv(1-u-v)},\\
 \delta_2&=\int_b^{1/3}\int_u^{(1-u)/2}
          \frac{\dd v\dd u}{uv(1-u-v)} .
 \end{split}
\]
As in \cite[(6.3)]{MS}, for fixed \(\ee>0\) both constants are
positive and
\[
 |\BB_j|=(\delta_j+o(1))\frac{a_2 x}{\log x}.                  \tag{8}
\]
To see this, first sum over representations in (7). For fixed
\(p_1,p_2\), the interval for \(p_3\) is
\([A/(p_1p_2),Y/(p_1p_2))\). Its lower endpoint is
\(\gg Y^{1/3}\), since \(A\asymp Y,\ p_1^3\le Y\) and
\(p_1p_2^2\le Y\). Its length is \(a_2x/(p_1p_2)\).
The prime number theorem gives
\[
 (1+o(1))\frac{a_2x}{p_1p_2(1-u-v)\log x},\qquad
 u=\frac{\log p_1}{\log x},\quad v=\frac{\log p_2}{\log x}.
\]
The denominator \(1-u-v\) stays bounded away from zero.
Partial summation over the other two primes yields the two integrals,
since \(\log Y/\log x=1+o(1)\). A representation with \(p_3<p_2\)
requires \((A/p_1)^{1/2}<p_2\le(Y/p_1)^{1/2}\), a bounded-ratio
interval with prime reciprocal sum \(O(1/\log x)\). All these
representations contribute \(O(a_2x/(\log x)^2)\). The remaining
ones are sorted and unique, proving (8) for sets.

\subsection{Distribution in reduced residue classes}
Define
\[
 E_j(q)=\max_{(c,q)=1}
 \left|\#\{v\in\BB_j:v\equiv c\pmod q\}
                 -\frac{|\BB_j|}{\ph(q)}\right|.
\]
For every \(H>0\) we shall prove
\[
 Q=x^{1/2-\ee/2},\qquad
 \sum_{q\le Q} E_j(q)\llc \frac{x}{(\log x)^H}.               \tag{9}
\]
We give details because the constraints in (7) involve several
prime factors at once, and the required estimate concerns the
indicator of a set of integers.

\topic{Characters of small conductor}
By character orthogonality the principal character contributes
an error at most \(O(Yz^{-1}\log x)/\ph(q)\). Indeed a common
prime factor of a product and \(q\) is at least \(z\), and \(q\) has
\(O(\log x)\) prime factors. Summation costs at most another logarithm.
Writing \(q=\ell f\) for a character induced from a primitive character
of conductor \(f>1\), we bound the other terms by
\[
 \sum_{\ell\le Q}\frac1{\ph(\ell)}
 \sum_{1<f\le Q/\ell}\frac1{\ph(f)}
 \sum_{\chi\bmod f}^{*}
 \left|\sum_{\substack{v\in\BB_j\\(v,\ell)=1}}\chi(v)\right|,
                                                               \tag{10}
\]
using \(\ph(\ell f)\ge\ph(\ell)\ph(f)\). The star denotes primitive
characters.

For \(f\le(\log x)^R\), with \(R\) fixed, dropping \((v,\ell)=1\)
costs \(O(Yz^{-1}(\log x)^{R+2})\) in (10). Write each \(v\) as
its unique nondecreasing triple of primes. Membership is the union
of the tests (7) over at most six permutations. This is a fixed
Boolean combination of monomial comparisons. For fixed first two
primes the third lies in a bounded union of intervals with endpoints
between \(z\) and \(Y/(p_1p_2)\) if nonempty. Siegel--Walfisz
\cite[Theorem~10.11]{Ked} bounds its nonprincipal character sum by
\(O_{R,B}(Y/(p_1p_2(\log x)^B))\) for any fixed \(B\), by summing
over reduced classes and increasing the saving. Summing prime
reciprocals and then choosing \(B\) large enough absorbs the
logarithms from \(f\) and \(\ell\).

\topic{Characters of large conductor}
Split the remaining conductors into intervals \(F\le f<2F\) and the
three prime variables into dyadic intervals, retaining boxes meeting
the constraints. We can separate the comparisons at the cost of
a fixed power of \(\log x\). Here are details of this step.

Replace comparisons of integral monomials with real thresholds by
equivalent comparisons with integer thresholds, respecting strict
endpoints. Both sides of every comparison are now positive integers
at most \(x^{B_0}\) for fixed \(B_0\). Unequal logarithms differ by
at least \(x^{-B_1}\) for some fixed \(B_1>B_0\). Round each logarithm
of a variable or constant on a grid of mesh \(x^{-B_1-2}\).
The accumulated rounding error in a comparison is less than half
the gap. Moving the boundary by half the gap to include or exclude
equality makes each test an interval condition on an integer linear
combination of grid indices.

Embed the possible indices and sums in a cyclic group of polynomial
size large enough to avoid wraparound. The normalized Fourier
coefficients of an interval have absolute sum \(O(\log x)\), by
the geometric sum bound \(O(1/\min(k,N-k))\) at frequency
\(0<k<N\) on a group of order \(N\). Each character of the linear
combination separates into factors in the three variables.
Products and complements handle the fixed Boolean combination
with a total coefficient norm \((\log x)^{O(1)}\).

For each separated term group one prime against the product of the
other two. The lengths \(U,V\) of their ranges, taken up to constant
factors, satisfy \(UV\ll Y\) and \(\max(U,V)\ll Y/z\).
Coprimality with \(\ell\) separates as well. Coefficients on the
first side have absolute value at most one, and those on the second
at most two by unique factorization. By Cauchy--Schwarz and the
multiplicative large sieve~\cite[Theorem~16.2]{Ked}, the contribution
for fixed \(\ell\) and a given block before multiplication by the Fourier coefficient
is at most a constant times
\[
 \frac{\sqrt{UV(U+F^2)(V+F^2)}}F
 \ll \frac{Y}{F}+\sqrt{YU}+\sqrt{YV}+F\sqrt Y .                \tag{11}
\]
Indeed the weight \(1/\ph(f)\) is at most \(F^{-1}f/\ph(f)\),
and the two squared coefficient norms are \(O(U)\) and \(O(V)\).
The middle terms save a power of \(x\) since \(z=x^{1/10}\), and
\(F\le Q\) gives \(F\sqrt Y\ll x^{1-\ee/2}(\log x)^{C/2}\).
The dyadic blocks, Fourier coefficients and sum of \(1/\ph(\ell)\)
cost only fixed powers of \(\log x\). Taking \(R\) large in terms of
\(C,\ee,H\) absorbs these losses in \(Y/F\). This proves (9).

\subsection{The remaining distribution hypotheses}
Let \(X_j=\#\{n:L_2(n)\in\BB_j\}\). If \((d,a_1\Delta)=1\), then
\(d\mid L_1(n)\) specifies a reduced class of \(L_2(n)\) modulo
\(a_2d\), by the argument for (6) with the forms exchanged.
As \(L_2(n)\) runs through its class modulo \(a_2\) in \([A,Y)\),
we get
\[
 \left|\sum_{\substack{n:\ d\mid L_1(n)\\ L_2(n)\in\BB_j}}1
        -\frac{\ph(a_2)}{\ph(a_2d)}X_j\right|
 \le E_j(a_2d)+\frac{\ph(a_2)}{\ph(a_2d)}E_j(a_2).           \tag{12}
\]
Here the ratio is \(1/\ph_{L_2}(d)\) in the notation of \cite{MS}.
For \(d\le R_0\) the moduli \(a_2d\le Q\) are distinct.
Since \(\ph(a_2d)\ge\ph(a_2)\ph(d)\), the ratios sum to \(O(\log x)\).
By (9) with a larger exponent, the sum of the left side of (12)
is \(O_{C,\ee,H}(x/(\log x)^H)\) for any fixed \(H\).
This is stronger than part~(2) of Hypothesis~6.3.

Taking just the class modulo \(a_2\), (8) and (9) give
\[
 X_j=\frac{|\BB_j|}{\ph(a_2)}+O(E_j(a_2))
     =(\delta_j+o(1))\frac{a_2}{\ph(a_2)}\frac{x}{\log x}.     \tag{13}
\]
In particular \(X_j=(1+o(1))|\BB_j|/\ph(a_2)\), which gives
part~(3) for constant weight. We now record the sieve argument to
make explicit how these distribution estimates enter the lower bound.

\subsection{Counting integers in the switching step}
For \(L_1(n)\) prime and \(v=L_2(n)\) with \(P^-(v)\ge z\), use
the weight
\[
 W(v)=1-\frac12\sum_{\substack{z\le p<w\\p\mid v}}1
         -\frac12\ind_{\BB_1}(v)-\ind_{\BB_2}(v).              \tag{14}
\]
Let \(S_1\) count such \(n\) before weighting, \(S_2\) sum the
number of distinct prime divisors in \([z,w)\) over them, and
\(T_j\) count \(n\) with \(L_1(n)\) prime and \(L_2(n)\in\BB_j\).
Every element of \(\BB_j\) is \(z\)-rough. If \(\mathcal N\) is
the count in the proposition, then
\[
 \mathcal N\ge S_1-\tfrac12S_2-\tfrac12T_1-T_2-O(x^{9/10}).   \tag{15}
\]
Indeed two distinct prime divisors in \([z,w)\) make (14)
nonpositive. A repeated prime in that range accounts for at most
\(\sum_{z\le p<w}(x/p^2+1)=O(x^{9/10})\) exceptional \(n\), since
\(p>a_2\) for large \(x\). Otherwise a product of at least four
primes with at most one below \(w\) is at least \(zw^3>Y\).
A product of exactly three, sorted in increasing order with ties
allowed, belongs to \(\BB_1\) if exactly one is below \(w\), and
to \(\BB_2\) if none is. In either case \(W(v)\le0\). For \(v\in P_2\)
the weight is at most one. This proves (15).

The choice of indicators in (14) makes the passage from the sums
over triples in \cite[Appendix~A.2]{MS} to the sets used in
\cite[Appendix~A.4]{MS} explicit. Under (7) representation counts
can differ from set counts. For instance, take \(x=10^6\),
\(\ee=1/100\), \(L_1(n)=n+1,\ L_2(n)=n+3\), and \(n=1011892\).
Then \(L_1(n)=1011893\) is prime, while
\[
 1011895=5\cdot439\cdot461=5\cdot461\cdot439 .
\]
Here \(z<5<w<439\) and \(5\cdot461^2<2x+3\). Both orderings qualify
for the first set, which contains the integer only once. The example
concerns multiplicity in a finite sum. Equation (15) gives the
inequality needed in the asymptotic argument.

\subsection{The sieve products}
Set \(X=(a_1/\ph(a_1))\sum_n1/\log L_1(n)\). For \(i=1,2\) put
\[
 \alpha_i(p)=
 \begin{cases}
 0 & p\mid a_{3-i}\Delta,\\
 \ph(a_i)/\ph(a_i p)&p\nmid a_{3-i}\Delta,
 \end{cases}
 \qquad V_i(y)=\prod_{p<y}(1-\alpha_i(p)).
\]
Extend \(\alpha_i\) multiplicatively on squarefree integers.
A prime dividing \(a_{3-i}\) cannot divide \(L_{3-i}\), and at any
other prime dividing \(\Delta\) such divisibility forces \(p\mid L_i\).
This is excluded in the first sequence by primality and in the
switched sequence by roughness, since the exceptional primes are
bounded by a fixed power of \(\log x\).

For \(y\) above the exceptional primes dividing \(a_1a_2\Delta\),
a check at each prime gives, for either \(i\),
\[
 V(y):=\frac{a_i}{\ph(a_i)}V_i(y)
 =\prod_{p<y}\frac{1-\nu(p)/p}{1-1/p}
 =(1+o(1))\SSer\,\frac{e^{-\gamma}}{\log y}.                  \tag{16}
\]
For the last estimate take \(y\) at least a fixed positive power of
\(x\). The tail of the singular product is then a product of
\(1-1/(p-1)^2\). At each \(p>2\) the local factor of \(\SSer\)
is at least this generic factor, and admissibility gives a factor
at least \(2\) at \(2\). Thus \(\SSer\gg1\) uniformly.

For \(p>2\), \(\alpha_i(p)\le1/(p-1)\), and
\(\alpha_i(2)\le1/2\) by admissibility. Mertens' theorem gives
\(\prod_{u\le p<v}(1-\alpha_i(p))^{-1}\ll\log v/\log u\)
uniformly for \(2\le u\le v\). We may therefore apply the linear
sieve of \cite[Lemma~A.1]{MS} at level \(R\) and cutoff
\(2\le y\le\sqrt R\), with \(s=\log R/\log y\).
For main mass \(X'\) and product \(V_i(y)\), its lower and upper
terms are \(X'V_i(y)(f(s)-O(\rho))\) and
\(X'V_i(y)(F(s)+O(\rho))\) respectively, for fixed small
\(\rho>0\). The remainders are bounded by \(O_\rho(1)\) times
the sum of absolute distribution errors for squarefree moduli
up to \(R\) supported on primes below \(y\). The sieve functions
satisfy
\[
 \begin{array}{ll}
 sF(s)=2e^\gamma &(1\le s\le3),\qquad (sF(s))'=f(s-1)\quad(s>3),\\
 sf(s)=0 &(1\le s\le2),\qquad (sf(s))'=F(s-1)\quad(s>2).
 \end{array}
\]

\subsection{The cutoff for the upper sieve}
For \(S_1\) sieve \(L_2(n)\) at level \(R_0\) and cutoff \(z\).
The local densities are \(\alpha_1(d)\) by (6). Hence
\[
 S_1\ge X V_1(z)\bigl(f(5-10\ee)-O(\rho)-o(1)\bigr).
\]
For \(S_2\) divide \(z\le p<w\) into dyadic intervals
\([P,P')\), \(P'\le2P\), truncating the last interval at \(w\).
For each such \(p\), impose \(p\mid L_2(n)\) and sieve
\(L_2(n)/p\) at level \(R=R_0/P\). The mass is
\(X\alpha_1(p)\) and the densities remain \(\alpha_1(d)\),
since \(p\ge z\) and every prime of \(d\) is below \(z\).
In particular \(pd\le2R_0\). The prime \(p\) is recovered as the
only prime divisor of \(pd\) at least \(z\), so (6) bounds the
sum of all these remainders.

The range \(y\le\sqrt R\) in the sieve lemma requires attention
when \(P>x^{3/10-\ee}\). Take \(y=\min(z,\sqrt R)\).
The smaller cutoff only increases the upper count. Write
\(s_P=\log R/\log z\), so \(s_P\ge5/3\).

If \(s_P<2\), the interval \([y,z)\) lies above all exceptional
primes. Mertens' theorem and \(F(s)=2e^\gamma/s\) on \([1,3]\) give
\[
 \frac{V_1(y)}{V_1(z)}=\frac{\log z}{\log y}+o(1)=\frac{2}{s_P}+o(1),
 \qquad \frac{2}{s_P}F(2)=F(s_P).
\]
Thus the leading upper bound in \cite[Appendix~A.3]{MS} is unchanged.
For \(s_P\ge2\) the original cutoff \(z\) already applies.
On each block \(s_P=5-10\ee-10\log p/\log x+O(1/\log x)\).
Using continuity of \(F\), \(\alpha_1(p)=1/(p-1)\) here, and partial
summation over primes, we obtain
\[
 S_2\le XV_1(z)\left(\int_{1/10}^{b}
   F(5-10\ee-10u)\frac{\dd u}u+O(\rho)+o(1)\right).
\]
For \(T_j\), restrict to \(L_2(n)\in\BB_j\) and sieve \(L_1(n)\) at
level \(R_0\) with cutoff \(x^{1/6}\). This bounds primality from
above. By (12) and (13),
\[
 T_j\le X_jV_2(x^{1/6})\bigl(F(3-6\ee)+O(\rho)+o(1)\bigr).
\]
All remainders are negligible by (6) and (12) for fixed \(\rho\).
Dividing (15) by \(xV(z)/\log x\) and using (16), with
\(V(x^{1/6})/V(z)=3/5+o(1)\), gives a lower bound
\(\mathcal L(\ee)-O(\rho)-o(1)\), where
\[
 \mathcal L(\ee)=f(5-10\ee)
 -\frac12\int_{1/10}^{b}F(5-10\ee-10u)\frac{\dd u}{u}
 -\frac35 F(3-6\ee)\left(\frac{\delta_1}{2}+\delta_2\right).
                                                               \tag{17}
\]

\subsection{A positive margin}
Here is an explicit check of the sign in \cite[Appendix~A.5]{MS}.
As \(\ee\downarrow0\), \(\delta_2\to0\), and integration in \(v\)
gives \(\delta_1\to J\), where
\[
 J=\int_{1/10}^{1/3}\frac{\log(2-3u)}{u(1-u)}\dd u.
\]
For \(1\le t\le4\) put \(G(t)=tF(t)/(2e^\gamma)\).
The differential equations give \(5f(5)=\int_1^4F(t)\dd t\)
and \(G(t)=1\) for \(t\le3\). For \(3\le t\le4\) they give
\[
 G(t)=1+\int_3^t\frac{\log(v-2)}{v-1}\dd v .
\]
Indeed \(sf(s)=2e^\gamma\log(s-1)\) on \(2\le s\le3\).
After multiplying by \(5e^{-\gamma}\) and substituting \(t=5-10u\),
the first two terms of (17) at the limit become
\[
 2\int_1^4\frac{G(t)}t\dd t
       -5\int_{5/3}^4\frac{G(t)}{t(5-t)}\dd t .               \tag{18}
\]

The constant part \(G=1\) in (18) contributes \(\log 2\).
For the integral part, exchange the order of integration and use
\(\int_v^4(1/t-1/(5-t))\dd t=-\log(v(5-v)/4)\).
The last term of (17), after scaling, tends to \(-J\). Hence
\[
 \lim_{\ee\downarrow0}\mathcal L(\ee)=
 \frac{e^\gamma}{5}(\log 2-H_1-J),\qquad
 H_1=\int_3^4\frac{\log(t-2)\log(t(5-t)/4)}{t-1}\dd t .
\]
Since \(t(5-t)/4=1+(t-1)(4-t)/4\), the inequality
\(\log(1+a)\le a\) gives
\[
 H_1\le\int_3^4\frac{(t-3)(4-t)}4\dd t=\frac1{24},\qquad
 J\le\int_{1/10}^{1/3}\frac{1-3u}{u(1-u)}\dd u
 =\log\frac{4000}{2187}.
\]
Thus
\[
 \log 2-H_1-J\ge\log\frac{2187}{2000}-\frac1{24}
 \ge\frac{187}{2187}-\frac1{24}=\frac{767}{17496}>0 .
\]
By continuity fix a small \(\ee>0\), then a sufficiently small
\(\rho>0\), and take \(x\) large. By (16) and \(\SSer\gg1\),
the error \(O(x^{9/10})\) in (15) is negligible. We obtain
\[
 \mathcal N\gg_C \frac{xV(z)}{\log x}
       \gg_C \SSer\frac{x}{(\log x)^2},
\]
as required.\hfill\(\square\)

\clearpage
\section*{Verification and reproducibility}
The Lean~4.19.0 file \code{TWThreeSteps.lean} verifies the local
criterion and the implication from (1) for unbounded \(D\) to
infinitely many twin primes. Its theorem
\code{relaxed\_iff\_of\_lifting} takes as a hypothesis that each
admissible offset has a center satisfying (1). The count (3) proves
that hypothesis on paper. The distribution estimates, sieve
argument and reverse analytic construction have not been formalized.

The archived Lean run exited with code zero. Across the development,
43 public theorems were checked without proof placeholders or
user-declared axioms. The examples can be reproduced by trial
division. The check of the positive margin at the end of the
Appendix uses exact rational inequalities.
The shared Lean code, Python checks and run logs are in \code{anc/} in the source archive.

\begingroup\small
\section*{Contributions and disclosure}
\topic{Author contribution}
Rui Hao directed the research. He first suggested connecting prime addition with multiplication via exponentials and logarithms and exploring an algebraic tower. He proposed studying special Goldbach decompositions sufficient for the twin prime conjecture and asked which conditions could be weakened while retaining the implication. This motivated the one-sided problem.

\topic{AI assistance and human review}
OpenAI's ChatGPT and Codex assisted in formulating the congruence and the precise relaxation, developing and checking the analytic proof, reviewing references, performing calculations, writing verification code and drafting the text. The text was primarily generated by AI. Rui Hao has checked and understood parts of the argument. He has not independently verified every proof. He has authorized public posting of this version on Hexagon.

\topic{Distribution terms}
The \href{https://hexagonmath.org/licenses/nonexclusive-distrib-no-ai-training/1.0/}{HEX NOAI 1.0} license permits perpetual, non-exclusive distribution by Hexagon. It grants no permission to train or fine-tune AI or machine-learning models, including for commercial use.
\endgroup

\end{document}